\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,top=1.05in,bottom=1.05in,left=1.16in,right=1.16in,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,tikz-cd}
\usepackage[final]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fixed-point degrees of representation spheres for elementary abelian groups of rank two},
 pdfauthor={Rui Hao},pdfsubject={Equivariant stable homotopy theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\I}{\mathcal I}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\topdeg}{\deg\Phi^G}
\newcommand{\HH}{H\!k}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Cotor}{\operatorname{Cotor}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\lone}{\varprojlim\nolimits^{1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:\nolinkurl{#1}}}}
\allowdisplaybreaks[1]
\begin{document}
\title[Fixed-point degrees in rank two]{Fixed-point degrees of representation spheres\\
for elementary abelian groups of rank two}
\author{Rui Hao}
\thanks{Rui Hao is the human contributor and submitter. The mathematical development, manuscript drafting, and internal checking were primarily performed using AI systems (OpenAI ChatGPT and Codex). The human contributor has checked and understood parts, but not all, of the proof. The internal computational and AI-based checks do not constitute independent human verification or peer review.}
\date{}
\begin{abstract}
Let \(p\) be an odd prime, \(G=C_p\times C_p\), and \(V\) the reduced real regular representation of \(G\).
We study the degrees obtained by taking geometric \(G\)-fixed points of genuine stable maps \(S^{nV}\to S^0\).
We prove that their integral image is \(p^{e_n}\Z\), where
\(1+\lfloor n/2\rfloor\leq e_n\leq p+1+\lfloor n/2\rfloor\)
for every positive integer \(n\).
Thus the valuation grows at rate \(1/2\) for fixed \(p\).
Each quotient of order \(p\) forces the same lower bound. The upper bound requires one map for the whole group.
We construct such maps using a twisted Steinberg summand of a quotient of a complex Stiefel manifold.
The residual actions at the subgroups of order \(p\) allow us to control the extension in isotropy separation by two consecutive stages of one Adams tower.
At the prime three we use a separate choice of characters and a lifting argument.
The graded algebra of degree images is not finitely generated.
\end{abstract}
\maketitle
\markboth{Fixed-point degrees in rank two}{Fixed-point degrees in rank two}

\section{Introduction}\label{sec:intro}

Let \(G=C_p\times C_p\) and \(V=\R[G]\ominus\R\), with \(p\) odd.
A genuine stable map \(f:S^{nV}\to S^0\) has an ordinary degree at the full group, since \(V^G=0\).
For \(n>0\) this is the only degree visible on composing with the zero section
\(a_{nV}:S^0\to S^{nV}\). Indeed, \(V^H\) has positive dimension at every proper subgroup \(H\).
Write
\[
 d_n(f)=\topdeg f,\qquad
 M_n^{\Z}=[S^{nV},S^0]^G,\qquad R=\Z_{(p)},\qquad M_n=M_n^{\Z}\otimes R .
\]
The brackets denote maps in the genuine stable category indexed on a complete universe.
Set \(I_n=d_n(M_n)\subset R\). The maps in the inverse system are
\begin{equation}\label{eq:tower}
 M_n\longrightarrow M_{n-1},\qquad
 f\longmapsto f\circ(1\wedge a_V).
\end{equation}
They preserve \(d_n\), so the induced arrows on the ideals are inclusions.
Our main result estimates the index at each stage.

\begin{theorem}\label{thm:main}
For each odd prime \(p\) and integer \(n\geq1\), some integer \(e_n=e_n(p)\) satisfies
\[
 d_n(M_n^{\Z})=p^{e_n}\Z,\qquad I_n=p^{e_n}R,\qquad
 \boxed{\quad 1+\floor{n/2}\ \leq\ e_n\ \leq\ p+1+\floor{n/2}.\quad}
\]
In particular, for fixed \(p\) we have \(\lim_{n\to\infty}e_n/n=1/2\).
\end{theorem}

The lower bound follows from Iriye's calculation for \(C_p\) \cite{Ir}, as restated and reproved in \cite{BHZ}.
For an order-\(p\) subgroup \(L\), the map \(\Phi^L f\) retains an action of \(G/L\).
Its source is the sphere of \(n\) copies of the reduced real regular representation of this cyclic quotient.
Taking the remaining geometric fixed points tests the same integer \(d_n(f)\) for every \(L\).
The content of the upper bound is that a \emph{single} genuine map attains the resulting divisibility bound within a factor of \(p^p\), independent of \(n\).

\subsection{The degree problem}
Balderrama, Hou and Zhang \cite[Question~1.1.1, Example~2.2.3]{BHZ}
formulate the geometric fixed point problem for representation-graded stems and relate the degree image to Euler multiplication in the Burnside ring.
For cyclic \(p\)-groups they compute degree lattices for sums of faithful complex characters. They also describe the projection to cyclic marks for a general \(p\)-group
\cite[Theorems~1.1.2 and~2.2.13]{BHZ}.
For \(nV\) every cyclic mark of \(fa_{nV}\) vanishes.
Theorem~\ref{thm:main} gives a quantitative partial answer to \cite[Question~1.1.1]{BHZ} for \(H=G\) and \(\alpha=nV\).
The projection in \cite[Question~1.2.13]{BHZ} has zero image in this example.
The residual cyclic quotients constrain the missing mark.
The unit sphere \(S(nV)\) has \(p+1\) nonempty strata of nontrivial isotropy, so results requiring a free unit sphere, such as \cite[Theorem~1.0.1]{BHZself}, have different hypotheses.

There is a simple comparison using multiplicative norms.
For each line \(L\) put \(\rho_L=\R[G/L]\ominus\R\).
Each norm from \(L\) covers the summands of \(V=\bigoplus_L\rho_L\) other than \(\rho_L\).
Smashing all \(p+1\) norms gives an asymptotic upper bound of \((p+1)/(2p)\) for \(e_n/n\).
In Section~\ref{sec:marks} we also identify the intersection of the Euler images obtained by omitting one entire summand \(n\rho_L\) at a time.
The bound in Theorem~\ref{thm:main} controls the index of the full Euler image in that intersection.

\subsection{The construction}
Let \(k=\F_p\), \(q=p-1\), \(m=q/2\), and \(D=p^2-1\).
The auxiliary spectrum \(Y\) is a desuspension by \(p\) of a twisted Steinberg summand of a space of unitary \(p\)-frames modulo translations.
We use a right action on the columns to specify its genuine \(G\)-structure.
Two properties of this action are crucial.
First, we can find maps
\[
 S^0\xrightarrow{\eta}Y\xrightarrow{\varepsilon}S^{dV},
 \qquad\topdeg(\varepsilon\eta)=1,
 \qquad
 d=\begin{cases}2p-1 & p\geq5,\\4&p=3.\end{cases}
\]
Second, one obtains the following annihilator for the \emph{whole} restriction group.
Here and in the construction of \(Y\) we work \(p\)-locally.

\begin{theorem}\label{thm:ann}
For \(Y\) as in Definition~\ref{def:Y} and every \(N\geq1\),
\[
 p^{r_N}[S(NV)_+,Y]^G_{(p)}=0,\qquad
 r_N=\begin{cases}
  1+\lceil N/2\rceil&p\geq5,\\
  2+\lfloor N/2\rfloor&p=3 .
 \end{cases}
\]
\end{theorem}

For \(N=n+d\) the second property yields an extension of \(p^{r_N}\eta\) over \(a_{NV}\).
Composing with \(\varepsilon\) and cancelling \(dV\) gives the class of degree \(p^{r_N}\) in Theorem~\ref{thm:main}.
The shift \(d=4\) at the prime three requires an obstruction calculation at two of the four lines.

For the construction of finite spectra with cohomology free over Steenrod subalgebras, see Mitchell \cite{Mit}.
Arone \cite[Theorems~0.4 and~2.2]{Ar} encounters the same Stiefel manifold and exterior degrees in the study of layers evaluated on odd-dimensional spheres.
Sankar's complement decomposition \cite[Proposition~2.10]{San} gives the algebraic restriction of the Steinberg representation used here.
There is also a genuine equivariant precedent. Barthel, Hausmann, Naumann, Nikolaus, Noel and Stapleton
\cite[Theorem~4.1 and Proposition~4.2]{BH} use the work of Arone, Dwyer, Lesh and Mahowald to construct finite spectra with underlying type two and full geometric fixed points of type zero in rank two.
Their construction uses induction to \(U(p^2-1)\) and a fixed torus of dimension \(p^2-1\).
Here the torus has dimension \(p\).
We need both the degree ranges and the Steenrod module structures of the fixed points, including those at every line.

To prove Theorem~\ref{thm:ann}, we separate the free and line contributions to a single mapping spectrum.
The two terms have cohomology free over \(\A(1)\) and \(\A(0)\), respectively.
The relevant representation dimensions are \(N(p^2-1)\) and \(N(p-1)\), while the two vanishing slopes in stem degree per unit of filtration are \(2(p^2-1)\) and \(2(p-1)\).
Both estimates therefore reach stem zero near filtration \(N/2\).
A filtration of the dual Steenrod algebra gives explicit intercepts for the two vanishing lines.
We use them at consecutive stages of the \emph{same} ordinary Adams tower.
This controls the intervening extension without choosing compatible linewise lifts.
A finite Postnikov argument gives zero homomorphisms in degree zero before any completion.
For a related use of vanishing functions to bound exponents of Postnikov sections, see \cite[Proposition~3.2]{Mat}.

\subsection{Qualitative limits}
Carlsson \cite[pp.~197--198, Theorems~A(a) and~C]{Car} already gives vanishing for the inverse limit of the levelwise \(p\)-completed groups in \eqref{eq:tower}.
We explain in Section~\ref{sec:limits} the formal consequences for the original groups, including
\(\varprojlim M_n=0\) and \(\lone M_n\cong\Z_p/R\).
These conclusions require no estimate of the rate in Theorem~\ref{thm:main}.
The latter concerns maps chosen separately at each stage.

\section{Euler images and cyclic quotients}\label{sec:marks}

For a real \(G\)-representation \(U\) put
\[
 B(U)=\im\big([S^U,S^0]^G\xrightarrow{a_U^*}A(G)\big).
\]
By the cofibre sequence \(S(U)_+\to S^0\to S^U\), this is the kernel of restriction to \(S(U)_+\).
All groups in this section are integral unless specified otherwise.
Grouping nontrivial complex characters by their kernels and pairing conjugates gives
\begin{equation}\label{eq:decomp}
 V=\bigoplus_{\abs L=p}\rho_L,\qquad
 (\dim V,\dim V^L,\dim V^G)=(D,q,0).
\end{equation}
Denote the mark at \(H\) by \(\phi_H\). Set
\[
 \Theta=[G/1]-\sum_L[G/L]+p[G/G].
\]
Its proper marks vanish and \(\phi_G(\Theta)=p\).
The subgroup of \(A(G)\) with zero proper marks is \(\Z\Theta\).
Indeed, if the coefficient of \([G/G]\) is \(c\), the line marks force each coefficient of \([G/L]\) to be \(-c/p\), and the trivial mark forces the free coefficient to be \(c/p\).
Injectivity of marks gives \(\Theta^2=p\Theta\).

\begin{lemma}\label{lem:integral}
For \(n>0\) the integral image of \(d_n\) is \(p^{e_n}\Z\) for some \(e_n\geq1\).
Moreover, \(B(nV)=p^{e_n-1}\Z\Theta\). The exponent is unchanged on passing to \(R\).
\end{lemma}
\begin{proof}
The proper marks of \(fa_{nV}\) vanish since the corresponding fixed zero sections factor through positive-dimensional spheres.
Its remaining mark is \(d_n(f)\).
The restriction of \(\Theta\) to any proper subgroup vanishes by injectivity of the marks there.
Thus \(\Theta\) acts by zero on the stable cohomotopy of each subquotient of a finite \(G\)-cell filtration of \(S(nV)_+\).
By exactness a power \(\Theta^j\) restricts to zero on the whole space.
Consequently \(p^{j-1}\Theta\in B(nV)\), with top mark \(p^j\).
The assertions now follow from the integral lattice just computed and flatness of localization.
\end{proof}

For \(C=C_p\) denote its reduced real regular representation by \(\lambda_C\). Put \(b(n)=1+\floor{n/2}\) for \(n>0\).
We use Iriye's theorem \cite{Ir} via \cite[Theorem~1.1.2 and Example~1.1.4]{BHZ}, which give
\[
 \im\big([S^{n\lambda_C},S^0]^C\xrightarrow{\deg\Phi^C}\Z\big)=p^{b(n)}\Z.
\]
Choose a complex structure by pairing conjugate characters. Then \(n\lambda_C\) is the realification of a sum of \(nm\) faithful characters counted with multiplicity, so the exponent is \(1+\floor{nm/q}\).
Localization would suffice here, by the cyclic analogue of Lemma~\ref{lem:integral} using \(p[C/C]-[C/1]\).
For each \(L\) the map \(\Phi^L f\) is genuine for \(G/L\) and \(\Phi^{G/L}\Phi^L f\simeq\Phi^G f\).
Hence
\begin{equation}\label{eq:lower}
 e_n\geq b(n).
\end{equation}

One can check the extra unit in this exponent directly by equivariant complex \(K\)-theory.
Pull the unit back along a cyclic map of fixed degree \(d\).
Under the Bott isomorphism its coefficient \(x\in\Z[z]/(z^p-1)\) has augmentation zero, since forgetting the action gives a torsion stable stem in positive degree.
After Euler multiplication, evaluation at a generator gives \(d\) by linearization of the Burnside ring.
At a primitive \(p\)-th root \(\zeta\) each of the \(nm\) Euler factors has \((1-\zeta)\)-valuation one, and \(x(\zeta)\) contributes at least one more.
Thus \(qv_p(d)\geq nm+1\) for \(d\ne0\), giving \eqref{eq:lower} also for even \(n\).

\subsection{Omitting one line at a time}
There is an exact comparison in the Burnside ring.
For a line \(L\) let \(W_L(n)=n\bigoplus_{J\ne L}\rho_J\), where \(J\) ranges over the lines other than \(L\).

\begin{proposition}\label{prop:face}
For \(n\geq1\),
\[
 \bigcap_L B(W_L(n))=p^{b(n)-1}\Z\Theta,\qquad
 \frac{\bigcap_L B(W_L(n))}{B(nV)}\cong\Z/p^{e_n-b(n)}\Z .
\]
\end{proposition}
\begin{proof}
Every proper subgroup has a nonzero fixed subspace in at least one \(W_L(n)\).
The intersection therefore has zero proper marks. Testing at any retained line gives divisibility of the top mark by \(p^{b(n)}\) as above.

Fix \(L\) and a cyclic map \(f:S^{n\lambda_L}\to S^0\) of fixed degree \(d=p^{b(n)}\).
The multiplicative norm \(N_L^G f\) has source \(S^{W_L(n)}\), since
\(\Ind_L^G\lambda_L=\R[G]\ominus\R[G/L]\).
Its top degree is \(d\), and at \(L\) its ordinary fixed degree is \(d^p\), by the indexed smash description and the geometric fixed point formula for norms
\cite[Section~2]{HHR}. All other proper marks after the zero section vanish.
Now \(\Res_L^G W_L(n)=pn\lambda_L\), and
\[
 pb(n)-1-b(pn)=
 \begin{cases}p-2&n\ \text{even},\\(p-3)/2&n\ \text{odd}.\end{cases}
\]
We can therefore take \(h:S^{pn\lambda_L}\to S^0\) of fixed degree \(d^p/p\).
Form \(N_L^G f-\operatorname{tr}_L^G h\) in degree \(W_L(n)\).
The transfer commutes with precomposition by the restricted zero section.
After precomposition with the zero section, the transfer term has \(L\)-mark \(p(d^p/p)\) by the double coset formula and \(G\)-mark zero.
This realizes \(p^{b(n)-1}\Theta\) for each \(L\). The quotient follows from Lemma~\ref{lem:integral}.
\end{proof}

In particular Theorem~\ref{thm:main} bounds the order of this quotient by \(p^p\).
This compares images in \(A(G)\). It does not identify the quotient with a group of compatible choices of nullhomotopies.

For comparison, smashing the \(p+1\) uncorrected norms with \(n\) replaced by \(t\) gives a map out of \(S^{ptV}\) with degree \(p^{(p+1)b(t)}\).
Precomposing with the complementary zero section gives \(e_n\leq(p+1)b(\ceil{n/p})\).
Even with varying multiplicities \(t_i\), a product of these norms covering \(nV\) satisfies \(p\sum_i t_i\geq (p+1)n\) by dimension.
Its valuation is at least \(\sum_i t_i/2\).
The improvement to \(1/2\) will come from constructing the maps simultaneously over all isotropy strata.

\section{A frame space and its geometric fixed points}\label{sec:frames}

Henceforth all spectra are \(p\)-local until Section~\ref{sec:limits}.
Functors on spectra are derived. We write \(U\) for passage to a spectrum with homotopy coherent action, retaining the action but forgetting the genuine universe.
Write \(G=(k^2,+)\), and use another copy \(\Delta\) of \((k^2,+)\) for translations.
Let \(K=\GL(\Delta)\). A linear form \(\alpha\) represents the character \(\zeta^\alpha\), with \(\zeta=\exp(2\pi i/p)\).
With \(x,y\) the coordinate forms on \(G\), let the ordered list of columns be
\[
 \mathcal C=
 \begin{cases}
 (x+ty)_{t\in k}&p\geq5,\\
 (x,y,x+y)&p=3 .
 \end{cases}
\]
Let \(\rho\) act on the sum \(D_{\rm fr}\) of these characters and let \(\tau\) be translation on \(W=\C[\Delta]\ominus\C\).
Put
\[
 Z=\Delta\backslash\operatorname{IsoEmb}_{\C}(D_{\rm fr},W),\qquad
 g[f]=[f\rho(g)^{-1}].
\]
The embeddings are linear isometries. Each nonzero translation fixes a subspace of complex dimension \(p-1\), so the action on complete \(p\)-frames is free.
The action of \(K\) on \(W\) permutes the basis of \(\C[\Delta]\), normalizes \(\Delta\), and induces an action commuting with \(G\) on \(Z\).
The compact smooth \(G\times K\)-manifold \(Z\) is an equivariant retract of a finite \(G\times K\)-CW complex.
Indeed, embed it equivariantly in a permutation representation, take an invariant tubular neighbourhood, and retract a finite invariant polyhedral neighbourhood inside it onto \(Z\).
Such an embedding follows by taking the translates of an ordinary embedding. A sufficiently fine invariant grid followed by barycentric subdivision supplies the polyhedron.

Let \(B_0\leq K\) be upper triangular, and \(s\) the permutation interchanging the coordinates.
Write \(\chi=\det^m\), with its values lifted to \(\{\pm1\}\), and put \(\epsilon_s=\chi(s)=(-1)^m\). Define
\begin{equation}\label{eq:idem}
 c=(p+1)q^2,\qquad b_\chi=\sum_{b\in B_0}\chi(b)b,\qquad
 e=c^{-1}b_\chi(1-\epsilon_s s)\in R[K].
\end{equation}
For the untwisted sum \(b_0\) the two double cosets give \(b_0^2=pq^2 b_0\) and \(b_0 s b_0=q^2(\sum_{g\in K}g-b_0)\).
Since \((\sum_{g\in K}g)(1-s)=0\), twisting by \(\chi\) gives \(e^2=e\).
In particular, the second factor in the numerator is \(1+s\) when \(p\equiv3\pmod4\).

\begin{definition}\label{def:Y}
Split the idempotent \eqref{eq:idem} on the genuine suspension spectrum
\[
 X=\Sigma_G^\infty Z_+\xrightarrow{Q}F\xrightarrow{\iota}X,
 \qquad \iota Q=e,\quad Q\iota=1,\qquad Y=\Sigma^{-p}F.
\]
The desuspension is by a trivial real representation. These are dualizable genuine spectra.
\end{definition}

For a matrix \(g\) let \(\ell_i(g)\) be the projective direction of its \(i\)-th row.
Put \(C_t=\sum_{\ell_2(g)=t}\chi(g)g\), for \(t\in\mathbb P^1(k)\).
The two cosets in \(ceg\) give
\begin{equation}\label{eq:rank}
 ceg=\chi(g)\big(C_{\ell_2(g)}-C_{\ell_1(g)}\big).
\end{equation}
The \(C_t\) have disjoint support, and any distinct pair of row directions occurs.
Hence the image \(P=eR[K]\) is free of rank \(p\) over \(R\).
This argument also keeps track of the integral lattice needed at three.

\subsection{Components and actions}
A point of \(Z^H\) determines a unique homomorphism \(\phi:H\to\Delta\) by
\begin{equation}\label{eq:comp}
 f\rho(h)=\tau_{\phi(h)} f\qquad (h\in H).
\end{equation}
Freeness gives uniqueness and the homomorphism law, commutativity of \(\Delta\) gives independence of the representative, and faithfulness of \(\rho\) gives injectivity.
The finitely many labels give a disjoint union of closed subspaces, with \(K\) acting on labels by postcomposition.
For \(H=G\) each label is an isomorphism. Fix compatible normalized Fourier vectors in \(W\), so that \(K\) permutes them without a phase.
Each column is then a unit vector on a prescribed Fourier line.
Consequently
\begin{equation}\label{eq:torus}
 Z^G=K\times T,\qquad
 T=\R^p/\left(\Z^p+\tfrac1p\Z(\alpha(e_1))_\alpha+
                         \tfrac1p\Z(\alpha(e_2))_\alpha\right).
\end{equation}
Here \(e_1,e_2\) are the standard basis and any integral representatives may be used.
The action on the first factor is left regular.
Taking geometric fixed points of a suspension spectrum and applying \eqref{eq:rank}, we obtain \(\Phi^G F\simeq\bigvee_{1}^{p}\Sigma^\infty T_+\).

Fix a line \(L=\langle l\rangle\), a complementary generator \(g\), and let \(E=G/L\).
Take the component \(Z_L\) labelled by \(\phi(l)=e_1\).
Write \(i_\alpha=\alpha(l)\), \(\lambda_\alpha=\alpha(g)\), and \(n_i=\#\{\alpha:i_\alpha=i\}\).
The weight space \(W_i\) has Fourier basis \((i,j)\) for \(j\in k\), excluding \((0,0)\).
With \(V_a(B)\) denoting the unitary \(a\)-frames in \(B\), we have
\begin{equation}\label{eq:line}
 Z_L=\Delta\backslash\prod_i V_{n_i}(W_i),\qquad
 Z^L=K\times_J Z_L,\qquad
 J=\operatorname{Stab}_K(e_1)=
 \left\{\begin{pmatrix}1&r\\0&h\end{pmatrix}:r\in k,\ h\in k^\times\right\}.
\end{equation}
The residual generator scales column \(\alpha\) by \(\zeta^{-\lambda_\alpha}\).
Inside \(Z_L\) the fixed tori are indexed by extensions of \(\phi\) sending \(g\) to \((r,h)\), \(h\ne0\).
Their columns have second Fourier coordinate \((\lambda_\alpha-ri_\alpha)/h\).
These descriptions give the actual inclusion \(Z^G\subset Z^L\).
For \(p\geq5\), the two cases are
\[
\begin{array}{ccll}
 l&g&(i_\alpha,\lambda_\alpha)&Z_L\\ \midrule
 (1,0)&(0,1)&(1,t)&\Delta\backslash U(p)\\
 (z,1)&(1,0)&(z+t,1)&
 \Delta\backslash\big(S^{2p-3}\times(S^{2p-1})^{p-1}\big).
\end{array}
\]
The first quotient is a left quotient. At three the table in Section~\ref{sec:lines} lists all four choices.

\begin{lemma}\label{lem:branch}
Let \(H_0=\{\operatorname{diag}(1,h):h\in k^\times\}\) and \(a_\chi=q^{-1}\sum_{b\in H_0}\chi(b)b\). There is a genuine \(E\)-equivalence
\[
 \Phi^L F\simeq a_\chi\Sigma_E^\infty (Z_L)_+ .
\]
It is compatible with the fixed subspace inclusion.
\end{lemma}
\begin{proof}
The underlying representation calculation is the rank-two instance of the decomposition by complements in \cite[Proposition~2.10]{San}.
Indeed, identify row directions with their kernels and pass from right to left modules by inversion.
In the untwisted augmentation module, subtracting the fixed point \([ke_1]\) from each complementary line gives a permuted basis.
For the twist and the action on spaces we give the matrices.
On right \(R[J]\)-modules take
\[
 a_\chi R[J]\longrightarrow eR[K],\quad z\longmapsto ez,
 \qquad
 v\longmapsto-\epsilon_s(c/q)a_\chi\pi_J(sv)
\]
in the two directions, where \(\pi_J\) keeps the \(J\)-coordinates.
As \(sB_0\cap J=\varnothing\) and \(sB_0s\cap J=H_0\), we have \(\pi_J(se)=-\epsilon_s(q/c)a_\chi\).
Thus the composite on \(a_\chi R[J]\) is the identity. Both modules are free of rank \(p\) over \(R\), by \eqref{eq:rank} and \([J:H_0]=p\), so the maps are inverse.

Use left coset representatives in \(R[K]=\bigoplus_{gJ}gR[J]\).
Extend the maps by the respective projections and evaluate the resulting matrices on the left \(J\)-action on \(\Sigma_E^\infty (Z_L)_+\).
This preserves compositions and gives the two inverse maps on the retracts of \eqref{eq:line}.
The same strict \(J\)-action is defined on the arrow \(Z_L^E\hookrightarrow Z_L\), so the matrices apply to its suspension as an arrow as well.
\end{proof}

\section{Underlying cohomology of the frame summand}\label{sec:under}

Use mod \(p\) cohomology throughout, reduced on based spaces. Let \(\A\) be the Steenrod algebra, \(\A(0)=\Lambda(\beta)\) and \(\A(1)=\langle\beta,\mathcal P^1\rangle\).
We calculate the freeness and grading of the frame summand with the projector and action specified above.

\begin{proposition}\label{prop:under}
\(H^*(UF)\) is free over \(\A(1)\) on generators in degrees
\[
 p^2-3+\sum_{j\in S}\big(2(p^2-j)-1\big),\qquad
 S\subseteq\{2,\ldots,p-1\},
\]
with one generator per subset.
\end{proposition}

\begin{proof}
Filter the construction by successively choosing columns.
At each partial frame stage take the homotopy quotient by \(\Delta\), using a functorial free contractible \(\Delta\)-space so that \(K\) still acts.
We use these spaces only for ordinary cohomology. At the last stage the projection to \(Z\) is an underlying equivalence by freeness. No fixed point calculation uses this replacement.

Start with
\[
 S_\Delta=H^*(B\Delta)=\Lambda(a,b)\otimes k[u,v],
 \qquad \beta a=u,\quad \beta b=v.
\]
Write \(U_1=u^q,\ U_2=v^q,\ J_0=U_1-U_2,\ \ell_0=uvJ_0\), and
\[
 C_0=\ell_0^q=U_1D_0-U_1^{p+1},\qquad
 D_0=\sum_{i=0}^{p}U_1^{p-i}U_2^i.
\]
Multiplying first over the second coordinate gives
\begin{equation}\label{eq:chern}
 \prod_{(i,j)\ne(0,0)}(T+iu+jv)=T^{p^2-1}-D_0T^q+C_0 .
\end{equation}
At step \(j\) the previously chosen \(j-1\) columns give trivial lines.
The next column lies in the unit sphere bundle of their orthogonal complement, of complex rank \(p^2-j\).
Its Euler classes, read successively by pullback, are \(C_0\), then \(p-2\) zeros, then \(-D_0\).

The first class is regular. Write \(\mathsf H_j\) for cohomology at stage \(j\).
The Gysin sequences give \(\mathsf H_1=S_\Delta/(C_0)\) and
\begin{equation}\label{eq:gys}
 0\longrightarrow \mathsf H_{j-1}\longrightarrow \mathsf H_j
   \longrightarrow \Sigma^{2(p^2-j)-1}\mathsf H_{j-1}\longrightarrow0
 \qquad (2\leq j\leq p-1).
\end{equation}
These are sequences of \(S_\Delta\)-modules with the graded suspension convention, equivariant for \(K\), and linear over \(\A(1)\).
Indeed the complex Thom class \(\mathcal U\) lifts integrally, and
\(\mathcal P^1\mathcal U=(\sum z_i^q)\mathcal U=0\) for Chern roots \(z_i\).
The first \(q\) Chern classes vanish by \eqref{eq:chern}, so Newton's identities give the last equality.
This also follows by applying the Cartan formula to the Thom classes of line bundles.
The connecting map has the usual sign for the odd suspension.

Multiplication by \(D_0\) is injective on \(\mathsf H_1\). Its restrictions to \(u=0,v=0,u=hv\) for \(h\in k^\times\) are respectively \(U_2^p,U_1^p,(p+1)U_2^p\), so it shares no factor with \(C_0\).
Furthermore \(\mathcal P^1D_0=C_0,\ \mathcal P^1C_0=0\), by \(\mathcal P^1U_i=-U_i^2\).
Thus multiplication by \(D_0\) commutes with the two operations after the first quotient.
Apply the kernel--cokernel sequence to this multiplication on \eqref{eq:gys}.
Inductively the middle multiplication is injective and the three cokernels again form a short exact sequence.
The final Gysin sequence therefore gives an actual filtration of \(\mathsf H_p\) by the specified subset shifts of
\[
 R_0=S_\Delta/(C_0,D_0).
\]
The projection on cohomology is \(e^*=c^{-1}(1-\epsilon_s s^*)b_\chi^*\), in reverse order.
Applying it preserves exactness. By Appendix~\ref{app:block}, the block \(e^*R_0\) is one free \(\A(1)\)-module on a class of degree \(p^2-3\).
All projected subquotients are projective, so the filtration splits as graded \(\A(1)\)-modules.
\end{proof}

\section{The line summands}\label{sec:lines}

We compute at a line with the residual action of \(E=G/L\).
The ordinary cohomology of the partial homotopy quotients and their \(E\)-Borel cohomology can be computed together.
In \eqref{eq:line}, order the columns as below, and take the homotopy quotient of each partial frame space by \(\Delta\).
The action of \(H_0\) is retained by functoriality.
Since \(E\) commutes with \(\Delta\), adjoining the \(E\)-Borel construction amounts to taking the homotopy quotient by \(\Delta\times E\).
On the last space this calculates the Borel cohomology of \(Z_L\), since the projection to \(Z_L\) is an \(E\)-map and an underlying equivalence.
In particular, translations on the partial frames need not act freely.
All geometric fixed points are computed by \eqref{eq:comp}.

\subsection{The first two Euler classes}
Begin with \(\Lambda(a,b,\gamma)\otimes k[u,v,w]\), where \(\beta\gamma=w\) is the generator corresponding to \(g\).
Set \(f(z)=z^p-zv^q\) and \(H=w^q-v^q\). The Chern polynomial of \(W_i\) is
\[
 \begin{cases}
 T^p-v^qT+i f(u)&i\ne0,\\
 T^q-v^q&i=0.
 \end{cases}
\]
For each previous column in the same block remove the monic factor \(T+\lambda_\alpha w\).
Indeed, the tautological vector transforms as a map from the positive weight line \(\lambda_\alpha\) to the target.
For the new column evaluate the remaining polynomial at \(T=-\lambda_\alpha w\), since the space of maps uses the dual of its source.

For \(p\geq5\) and \(l=(1,0)\), take \(t=0,1\) first.
The Euler classes are \(f(u),H\).
In the quotient the original polynomial becomes \(T^p-w^qT=\prod_{t\in k}(T+tw)\).
After cancelling earlier factors, each new evaluation is zero.
For \(l=(z,1)\), choose the columns of weights \(1,0\) first.
The Euler classes are \(f(u)-f(w),H\). The rest are \(i f(u)-f(w)\), zero in the quotient since \(f(w)=wH\).

For \(p=3\) put \(z=x+y\) in the following table. The entries in each weight column are in frame order. The last column records the suspension in the third Gysin sequence.
\[
 \begin{array}{cccccc}
 l&g&\text{order}&(i_\alpha)&(\lambda_\alpha)&\text{shift}\\ \midrule
 (1,0)&(0,1)&x,y,z&(1,0,1)&(0,1,1)&3\\
 (0,1)&(1,0)&y,x,z&(1,0,1)&(0,1,1)&3\\
 (1,1)&(0,1)&x,y,z&(1,1,-1)&(0,1,1)&5\\
 (1,-1)&(0,1)&x,z,y&(1,0,-1)&(0,1,1)&5
 \end{array}
\]
The first two classes are \(f(u),H\) in all four rows.
When weight \(1\) is repeated, the first vector removes \(T\) after \(f(u)=0\), leaving \(T^2-v^2\).
The last class is \(H\) or \(-f(u)-f(w)\), hence zero in the quotient.

In all cases the first class is monic in \(u\), and the quotient is free over the remaining variables, making \(H\) regular there.
Consequently the two Gysin sequences give the ring
\begin{equation}\label{eq:two}
 \Lambda(a,b,\gamma)\otimes k[u,v,w]/(u^p-uw^q,v^q-w^q).
\end{equation}
Without the \(E\)-Borel construction the same calculation puts \(\gamma=w=0\).
Restriction to the fibre is this substitution.

\subsection{The quadratic weight and the remaining extensions}
On pullback by \(\operatorname{diag}(1,h)\) the two classes \(b,v\) have weight \(h\).
Among \(b^Bv^j\), \(0\leq j<q,\ B=0,1\), the quadratic weight is characterized by \(B+j\equiv m\bmod q\).
The image of \(a_\chi^*\) in \eqref{eq:two} is therefore
\begin{equation}\label{eq:quad}
 \Lambda(a,\gamma)\otimes k[u,w]/(u^p-uw^q)
 \otimes\langle X_0,Y_0\rangle,\qquad X_0=bv^{m-1},\quad Y_0=v^m .
\end{equation}
This is a module description. With \(\gamma=w=0\) it has dimension \(4p\) and endpoints \(p-2,3p-2\).
Since \(\beta X_0=Y_0\), both modules are free over \(\A(0)\).
Explicitly, \(\mathfrak h(tY_0)=(-1)^{|t|}tX_0,\ \mathfrak h(tX_0)=0\) gives
\(\beta\mathfrak h+\mathfrak h\beta=1\).

Here one sees a small correction needed when lifting a basis.
Let \(s_0\) lift the normal monomials from the ordinary quotient unchanged.
An \(\A(0)\)-linear section is
\[
 \sigma_2=\beta s_0\mathfrak h+s_0\mathfrak h\beta,\qquad
 \sigma_2(au^qY_0)=au^qY_0-uw^qX_0 .
\]
All other normal monomials lift unchanged.
Indeed, \(\beta(au^q)=uw^q\) in \eqref{eq:quad}, whereas the ordinary value is zero.

For each of the remaining \(p-2\) columns let \(r_j\) be the complex rank of the defining bundle and \(A_j\) the projected cohomology after that column.
The Euler class vanishes in cohomology by the preceding calculations.
Taking the full Gysin sequence and then the exact weight projection gives
\[
 0\longrightarrow A_{j-1}\longrightarrow A_j
    \longrightarrow\Sigma^{2r_j-1}A_{j-1}\longrightarrow0 .
\]
Complex linearity preserves the integral Thom class, so these sequences are \(\A(0)\)-linear with the odd suspension sign.
The quotient is projective by induction starting from \eqref{eq:quad}.
Thus the actual extensions are free, both with and without the \(E\)-Borel construction.
The shifts for \(p\geq5\) are \(2p-5,2p-7,\ldots,1\) in the first case and \(p-2\) copies of \(2p-1\) in the second.
The shifts at three were given above.

\begin{proposition}\label{prop:table}
The cohomology of \(U\Phi^L F\) is free over \(\A(0)\) at every line.
For all \(H\leq G\), \(H^*(U\Phi^H F)\) has total dimension \(d_F=p2^p\).
Its least and greatest nonzero degrees are as follows.
\[
\begin{array}{lrr}
 H&\text{least}&\text{greatest}\\ \midrule
 1 &p^2-3&2p^3-2p^2-2p+3\\
 L=\langle(1,0)\rangle,\ p\geq5 &p-2&p^2-p+2\\
 L=\langle(z,1)\rangle,\ p\geq5 &p-2&2p^2-2p\\
 L\ \text{in the first two rows at three}&1&10\\
 L\ \text{in the last two rows at three}&1&12\\
 G&0&p
\end{array}
\]
At every line the highest cohomology group has dimension one.
\end{proposition}
\begin{proof}
The line assertions follow from Lemma~\ref{lem:branch} and the shifts just computed.
The top term follows from \eqref{eq:torus}.
For the underlying term, add the shifts of Proposition~\ref{prop:under} to the width \(2p(p-1)+2\) of \(\A(1)\).
Each of the two free module calculations gives dimension \(4p\cdot 2^{p-2}\) after counting all shifts.
\end{proof}

\section{Borel cohomology with coefficients}\label{sec:borel}

In the application the source of the mapping spectrum contributes a second spectrum with an action.
We need a module statement for the diagonal action.
For a spectrum with a homotopy coherent \(E\)-action write \(T_{hE}\) for its homotopy orbits.

\begin{proposition}\label{prop:tensor}
Consider either triple
\[
 (E,T_0,\Bcal)=(G,UY,\A(1))
 \quad\text{or}\quad
 (G/L,U\Phi^L Y,\A(0)).
\]
There is a graded \(\Bcal\)-linear section \(\sigma\) of \(H^*((T_0)_{hE})\to H^*T_0\).
For each such choice and every spectrum \(B\) with coherent \(E\)-action and finite underlying spectrum, the map
\begin{equation}\label{eq:tensor}
 \begin{aligned}
 H^*(B_{hE})\otimes H^*T_0&\longrightarrow H^*((B\wedge T_0)_{hE}),\\
 \alpha\otimes z&\longmapsto\delta^*(\alpha\times\sigma z)
 \end{aligned}
\end{equation}
is a natural isomorphism of \(\Bcal\)-modules with the diagonal action.
Here \(\delta\) uses the same free \(E\)-space coordinate in both factors.
In particular the target is free over \(\Bcal\).
\end{proposition}

\begin{proof}
Start with the actual inclusions \(Z^G\hookrightarrow Z\) and \(Z^G\hookrightarrow Z^L\).
Write \(r_E=\rk E\) and \(\mathcal S_E=k[c_1,\ldots,c_{r_E}]\) for the polynomial part of \(H^*(BE)\) in degree-two generators.
Let \(s_E\) be the product of the first Chern classes of one nonzero character in each projective direction in \(E^\vee\).
On each proper subgroup at least one factor restricts to zero.
The pairs are equivariant retracts of finite CW pairs by the neighbourhood construction in Section~\ref{sec:frames}, taken also on fixed sets.
For the finite neighbourhood paired with its fixed set, every relative orbit cell has proper stabilizer, so \(s_E\) kills its Borel cohomology.
By the finite filtration a finite power kills the whole relative term, and hence also its retract.
After inversion and projection by \(e^*\), with the trivial shift understood, we get
\[
 H^*((T_0)_{hE})[s_E^{-1}]\cong
 \big(H^*(BE)\otimes H^*(\Phi^G Y)\big)[s_E^{-1}].
\]
This is an assertion about modules over the localized polynomial ring.
In particular the rank before inversion is \(2^{r_E}d_F\).

The torus of column phases acts on \(Z\) and preserves each component of \(Z^L\). It commutes with \(K\).
Paths in that torus give trivial monodromy on fibre cohomology.
The Borel spectral sequence therefore starts at
\(H^*(BE)\otimes H^*T_0\), free over \(\mathcal S_E\) of the same rank by Proposition~\ref{prop:table}.
There are only finitely many fibre rows, and the skeletal filtration converges degreewise.
Explicitly, if \(F^i\) is that filtration, set
\(D_jH^t=F^{t-j}H^t\).
This reindexes it as a finite filtration of the entire graded \(\mathcal S_E\)-module by fibre degree.
Thus the sum of the final row ranks equals the rank of the abutment.
The first nonzero differential would be nonzero over the fraction field, strictly decreasing the rank, which cannot subsequently increase.
All differentials vanish. The original, unlocalized edge map is surjective.
Since \(H^*T_0\) is graded free over \(\Bcal\), it admits the asserted section.

Take a homogeneous \(k\)-basis \(\{z_i\}\) of all of \(H^*T_0\).
By the adjunction between homotopy orbits and the constant action, the lifts \(\sigma z_i\) give a morphism
\[
 \HH\wedge T_0\longrightarrow\bigoplus_i\Sigma^{|z_i|}\HH
 \quad\text{in }\operatorname{Fun}(BE,\operatorname{Mod}_{\HH}).
\]
It is an equivalence, since forgetting the action detects equivalences and the underlying homotopy groups are evaluated by a full dual basis.
Smash with \(B\), take homotopy orbits, and map into \(\HH\) as modules.
Under adjunction each resulting summand pairs the two cohomology classes by multiplication in \(\HH\) after the diagonal on \(EE\).
This is exactly \eqref{eq:tensor}.
Naturality includes connecting maps in the \(B\)-variable, with that variable ordered first.
The Cartan formula and \(\Bcal\)-linearity of \(\sigma\) give the diagonal action, including the sign \((-1)^{|\alpha|}\) on the second term for \(\beta\).
Finally, with a free factor placed first, the map
\(b\otimes z\mapsto\sum b_{(1)}\otimes b_{(2)}z\)
identifies action on the free factor alone with diagonal action. Its inverse uses the antipode on \(b_{(2)}\).
\end{proof}

No compatibility of the chosen sections across different subgroups is needed.
The equivalence in the proof is one of \(\HH\)-modules. It gives no trivialization of the action on the spectrum \(T_0\) itself.

\section{A pairing through the auxiliary spectrum}\label{sec:pair}

\begin{proposition}\label{prop:pair}
Put \(d=2p-1\) for \(p\geq5\), and \(d=4\) for \(p=3\).
There are genuine maps
\[
 S^0\xrightarrow{\eta}Y\xrightarrow{\varepsilon}S^{dV}
 \qquad\text{such that}\qquad \topdeg(\varepsilon\eta)=1 .
\]
\end{proposition}

\begin{proof}
Choose a lattice basis for the quotient torus in \eqref{eq:torus}.
The stable splitting of \((S^1)_+\) as \(S^0\vee S^1\), smashed over this basis, gives a pair
\[
 S^p\xrightarrow{\sigma_T}\Sigma^\infty T_+
 \xrightarrow{h_T} S^p,\qquad h_T\sigma_T=1 .
\]
It is essential to work on the quotient torus. The covering torus maps to it with degree \(p^2\).
Giving the splitting trivial genuine action and including the fixed component indexed by \(g_0\in K\) yields a genuine map \(j_{g_0}:S^p\to X\).
Write \(\eta_{g_0}=\Sigma^{-p}Qj_{g_0}\).
On top spheres the geometric fixed points of these maps have coordinates \(eg_0\), generating \(P\).
The lower spheres after desuspension have negative degree and admit no nonzero maps to \(S^0\).
In particular
\[
 [\Phi^G Y,S^0]=P^\vee=\operatorname{Hom}_R(P,R)\cong R^p.
\]
We need a primitive functional in the image of \([Y,S^{dV}]^G\).

Let \(D_G\) denote genuine stable duality and put \(J_d=D_GY\wedge S^{dV}\).
Geometric fixed points are symmetric monoidal and preserve these duals \cite[Section~2]{HHR}.
If \(b_H\) is the greatest degree in Proposition~\ref{prop:table}, then \(U\Phi^H J_d\) has homotopy groups zero below
\begin{equation}\label{eq:conn}
 p+d\dim V^H-b_H .
\end{equation}
Indeed this is a mod \(p\) homology bound. For a finite \(p\)-local spectrum the first nonzero homotopy group is finitely generated, and would be detected in mod \(p\) homology by stable Hurewicz and Nakayama's lemma.

For a group \(M\) let \(\Pcal_M\) be its family of proper subgroups and \(\widetilde E\Pcal_M\) the cofibre of \(E\Pcal_{M+}\to S^0\), where \(E\Pcal_{M+}\) denotes \((E\Pcal_M)_+\).
We use the exact sequence
\begin{equation}\label{eq:obs}
 \pi_0^G J_d\longrightarrow \pi_0\Phi^G J_d=P^\vee
 \xrightarrow{\partial}\pi_{-1}^G(E\Pcal_{G+}\wedge J_d).
\end{equation}
For an \(M/H\)-cell in dimension \(j\), the relative group in degree \(i\) after smashing with \(J_d\) is \(\pi_{i-j}^H J_d\), by self-duality of finite orbits.
The sphere is compact, so cellular bounds pass to the union of the skeleta.

\smallskip
\noindent\emph{Primes at least five.}
At \(1\), the line \(\langle(1,0)\rangle\), the other lines, and \(G\), respectively, \eqref{eq:conn} equals
\[
 p^2+p-2,\qquad p^2-p-1,\qquad 1,\qquad 0 .
\]
First apply isotropy separation inside each line.
The free family term vanishes in degrees \(i\leq0\), so \(\pi_i^L J_d=0\) there by the geometric bound.
Apply separation again at \(G\). Now \(\pi_i^G(E\Pcal_{G+}\wedge J_d)=0\) for all \(i\leq0\).
The first arrow of \eqref{eq:obs} is an isomorphism.

On \(\Phi^G X\) take \(h_T\) on component \(g_0\) and zero on the others, calling the result \(h\).
Set \(\eta=\eta_{g_0}\) and \(\bar\varepsilon=c\,\Sigma^{-p}(h\Phi^G\iota)\).
Only the identity of \(K\) fixes this label and its coefficient in \(e\) is \(1/c\).
Thus \(\bar\varepsilon\Phi^G\eta=1\).
By \eqref{eq:obs}, \(\bar\varepsilon\) lifts to a genuine \(\varepsilon\).

\smallskip
\noindent\emph{The prime three.}
With \(d=4\), the bounds at \(1\), the four lines in table order, and \(G\) are
\[
 2,\quad 1,\quad 1,\quad -1,\quad -1,\quad 0 .
\]
The free term in each line again vanishes in degrees \(i\leq0\).
Thus \(\pi_i^LJ_4=0\) for \(i<-1\), and at \(i=-1\) only the last two lines can contribute.
Each of those two groups is cyclic over \(R\), since bottom Hurewicz identifies its reduction modulo \(3\) with the one-dimensional bottom mod \(3\) homology of \(\Phi^LJ_4\).

A model for \(E\Pcal_G\) is the join over the four lines of the inflated spaces \(E(G/L)\).
Indeed a proper subgroup has contractible fixed space in at least one factor, and \(G\) has empty fixed space in each factor.
Use the bar construction with one orbit of vertices in each factor.
All positive-dimensional relative cells contribute zero to \(\pi_{-1}^G\).
Thus the target of \(\partial\) in \eqref{eq:obs} is generated by at most two elements.
Choose a surjection onto it from \(R^2\).
By projectivity of \(P^\vee\cong R^3\), the arrow \(\partial\) factors through this surjection.
The map \(R^3\to R^2\) has a nonzero rational kernel vector. Clear denominators and divide out the common power of three in this free module.
Since \(R^2\) is torsion-free, the resulting primitive vector is still in the kernel.
This division takes place before mapping to the obstruction group.

By exactness we obtain a genuine \(\varepsilon:Y\to S^{4V}\) inducing that primitive functional.
It must take a unit value on at least one generator \(eg_0\) of \(P\).
Multiply \(\eta_{g_0}\) by the inverse unit to obtain \(\eta\).
\end{proof}

\section{Isotropy separation for the mapping spectrum}\label{sec:triangle}

Fix \(N\geq1\). In this section let \(T=S(NV)_+\) and write
\[
 T_{\rm s}=\bigvee_{L} S(N\rho_L)_+,\qquad T_{\rm f}=T/T_{\rm s}.
\]
These are the entire singular part and the free relative part.
Indeed each nonzero vector in a single block has stabilizer exactly its kernel \(L\), and two nonzero blocks force trivial stabilizer.
The block spheres are disjoint, and \(T_{\rm s}^L=T^L\).
Use the join decomposition of the unit sphere into the unit circles of its complex characters for compatible finite cell structures.
No cell away from the basepoint has stabilizer \(G\).

For \(P'=T_{\rm f},T,T_{\rm s}\) suppress the suspension spectrum notation.
Define ordinary spectra
\[
 \begin{aligned}
 A(P')&=\big(U(D_GP'\wedge Y)\big)_{hG},\\
 B(P')&=\Map^G(P',Y),\\
 C(P')&=\bigoplus_L\Map^{G/L}\big((P')^L,\Phi^L Y\big),
 \end{aligned}
\]
where \(\Map^G\) denotes the derived mapping spectrum.
There is a natural exact triangle
\begin{equation}\label{eq:triangle}
 A(P')\longrightarrow B(P')\longrightarrow C(P')\longrightarrow\Sigma A(P').
\end{equation}

To see this, smash \(EG_+\to S^0\to\widetilde EG\) with \(D_GP'\wedge Y\) and take derived categorical fixed points.
For the Adams isomorphism \cite[Main Theorem~1.7 and Lemma~5.10(i)]{RV} we use functorial cofibrant replacements in complete universes to obtain good models.
Here the normal subgroup is all of \(G\), and the factor \(EG_+\) makes \(EG_+\wedge D_GP'\wedge Y\) free. The adjoint representation is zero for finite groups.
For the last term put \(Y'=\widetilde EG\wedge Y\).
The map \(\Map^G(P',Y')\to C(P')\) is induced by geometric fixed points and \(\Phi^L Y'\simeq\Phi^L Y\).
On a free orbit both sides vanish.
On \(G/H_+\) with \(H\) a line, only \(L=H\) survives on the right.
Evaluation on the identity coset gives the map \((Y')^H\to U\Phi^H Y'\) of underlying spectra.
Its fibre is \((UY')_{hH}\simeq0\) since \(H\) has only one proper subgroup and \(UY'\simeq0\).
Cellular induction proves \eqref{eq:triangle}.

\subsection{The two connecting images}
Write \(A=A(T)\), \(A_{\rm f}=A(T_{\rm f})\), and so on.
Contravariance gives the diagram of triangles
\begin{equation}\label{eq:grid}
 \begin{tikzcd}[column sep=large,row sep=1.4em]
 A_{\rm f}\arrow[r,"\lambda","\sim"']\arrow[d,"j"']&
 B_{\rm f}\arrow[r]\arrow[d,"v"]&0\arrow[d]\\
 A\arrow[r,"b"]\arrow[d,"k_A"']&
 B\arrow[r]\arrow[d]&C\arrow[d,"\sim"]\\
 A_{\rm s}\arrow[r]&B_{\rm s}\arrow[r]&C_{\rm s}.
 \end{tikzcd}
\end{equation}
The columns are also exact triangles, by contravariant exactness on \(T_{\rm s}\to T\to T_{\rm f}\).
In particular \(B_{\rm f}\) need not inject on homotopy into \(B\).
Write \(\partial_i:\pi_i C\to\pi_{i-1} A\) for the middle connecting maps, and define
\[
 D_v=\im(\pi_1 B_{\rm s}\to\pi_0 B_{\rm f}),\qquad
 D_h=\im\partial_1 .
\]
These are subgroups of different groups. Exactness and \(v\lambda=bj\) give
\[
 \lambda_*^{-1}D_v=\ker(b_*j_*)=j_*^{-1}D_h,
 \qquad \ker j_*=\im(\pi_1A_{\rm s}\to\pi_0 A_{\rm f}),
\]
and the short exact sequences
\begin{equation}\label{eq:images}
 \begin{aligned}
 0&\longrightarrow\ker j_*\longrightarrow\lambda_*^{-1}D_v
   \xrightarrow{j_*} D_h\cap\ker(k_A)_*\longrightarrow0,\\
 0&\longrightarrow\pi_0 A/D_h\longrightarrow\pi_0 B
   \longrightarrow\ker\partial_0\longrightarrow0 .
 \end{aligned}
\end{equation}
The quotient \(\pi_0 B_{\rm f}/D_v\) identifies with the kernel of restriction to the singular part.
All these statements hold after smashing the entire diagram with any one ordinary spectrum and computing the connecting images anew.
This last qualification matters for the stages of the Adams tower.

\begin{proposition}\label{prop:ends}
The spectra \(A,C\) are bounded below, with finite \(p\)-groups in each homotopy degree and degreewise finite mod \(p\) homology.
Their cohomology is free over the indicated subalgebra and zero below the indicated degree.
\[
\begin{array}{ccc}
 &\text{subalgebra}&\text{lower bound}\\ \midrule
 A&\A(1)&a_A=p^2-p-2-DN\\
 C&\A(0)&a_C=-1-qN .
\end{array}
\]
\end{proposition}
\begin{proof}
At each line the based space \(T^L=S(N\rho_L)_+\) is free off the basepoint for \(E=G/L\).
By self-duality of free orbits, \(D_E(T^L)\) belongs to the thick tensor ideal they generate. Thus \(D_E(T^L)\wedge\Phi^L Y\) is \(E\)-free.
With the same functorial replacement in a complete \(E\)-universe and normal subgroup \(E\), the Adams isomorphism identifies the \(L\)-summand of \(C\) with
\[
 \big(UD_E(T^L)\wedge U\Phi^L Y\big)_{hE}.
\]
Use Proposition~\ref{prop:tensor} with \(B=UD_GT\) and \(B=UD_E(T^L)\), respectively.
The duals start in degrees \(1-DN\) and \(1-qN\).
Homotopy orbits do not lower these bounds. Add \(p^2-3-p\) and \(-2\) respectively, from Proposition~\ref{prop:table} and the shift defining \(Y\).

More explicitly, for \((E,W')=(G,NV)\) or \((G/L,N\rho_L)\) put \(d'=\dim W'\).
Dualize the sphere cofibration and take homotopy orbits to get the sequence induced by
\(S^{-W'}\to S^0\to D_E S(W')_+\).
Under the Thom isomorphism the first map pulls back by multiplication by the Euler class \(e(W')\), regular since it is a product of nonzero linear forms in the polynomial part of \(H^*(BE)\).
Hence as graded \(H^*(BE)\)-modules
\[
 H^*((UD_E S(W')_+)_{hE})\cong
 \Sigma^{1-d'} H^*(BE)/(e(W')).
\]
This formula leaves the Thom twist in Steenrod operations to be accounted for by \eqref{eq:tensor}.

Both finite coefficient spectra \(UY,U\Phi^L Y\) have zero Bockstein homology, since \(\A(1)\) is free over \(\Lambda(\beta)\).
They are rationally zero. Otherwise a primitive element of a free summand of \(R\)-cohomology would reduce to a nonzero cycle, whereas every boundary is the reduction of an integral \(p\)-torsion class.
Smashing with the finite duals still gives bounded below rationally trivial spectra with finitely generated homotopy groups in each degree, hence finite \(p\)-groups.
The homotopy orbit spectral sequence with terms \(H_i(E;\pi_j)\) has only finitely many terms in each total degree and preserves this finiteness. The mod \(p\) homology assertion follows in the same way.
\end{proof}

\section{Two vanishing estimates}\label{sec:adams}

We give a proof of the algebraic estimates to make their intercepts explicit.
The slopes are classical. See May and Milgram \cite[Theorem~1]{MM} for the odd-primary result of Liulevicius in the Bockstein case, and Miller and Wilkerson \cite[Main Theorem, Corollary~2.6 and Proposition~3.2]{MW} for the general theory.
For this application one must retain the intercepts uniformly as the representation grows.

\subsection{The tower}
Put \(H=\HH\), \(\I=\operatorname{fib}(S^0_{(p)}\to H)\), and \(Z'_s=\I^{\wedge s}\wedge Z'\) for any ordinary \(p\)-local spectrum \(Z'\).
Use the natural triangles
\begin{equation}\label{eq:adams}
 Z'_{s+1}\longrightarrow Z'_s\xrightarrow{j_s} H\wedge Z'_s
           \xrightarrow{k_s}\Sigma Z'_{s+1}.
\end{equation}
The first page and differential are
\[
 E_1^{s,t}=\pi_{t-s}(H\wedge Z'_s),\qquad d_1=j_{s+1}k_s:E_1^{s,t}\longrightarrow E_1^{s+1,t},
\]
with the suspension isomorphism understood.
For completeness, put \(M'_s=\Sigma^s H_* Z'_s\).
Multiplication splits the unit after smashing with \(H\), giving the comodule short exact sequences
\[
 0\longrightarrow M'_s\longrightarrow
 \Sigma^s H_*(H\wedge Z'_s)\longrightarrow M'_{s+1}\longrightarrow0.
\]
The middle term is cofree on \(M'_s\), using the antipode to untwist the diagonal coaction if necessary.
Splicing gives a cofree resolution.
On an \(H\)-module the Hurewicz map identifies homotopy with the coinvariants in homology, as may be checked on a wedge of suspensions of \(H\).
Taking coinvariants in this resolution gives exactly \(E_1,d_1\).
In particular
\begin{equation}\label{eq:cotor}
 E_2^{s,t}(Z')=\Cotor_{\A_*}^{s,t}(k,H_*Z').
\end{equation}
This calculation uses no convergence assertion.

\begin{lemma}\label{lem:intercept}
Suppose that \(H^*Z'\) is degreewise finite, zero below \(a\), and free over \(\A(i)\) for \(i=0\) or \(1\).
Put \(h_i=2p^{i+1}-1\) and \((c_0,c_1)=(1,2p)\).
Then
\[
 E_2^{s,t}(Z')\ne0\quad\Longrightarrow\quad t\geq h_i s+a-c_i .
\]
\end{lemma}

\begin{proof}
Use Milnor's description \cite[Theorems~2 and~3]{Mil} with \(\xi_0=1\),
\[
 \begin{aligned}
 \A_*&=k[\xi_1,\xi_2,\ldots]\otimes\Lambda(\tau_0,\tau_1,\ldots),\\
 |\xi_u|&=2(p^u-1),\qquad |\tau_u|=2p^u-1,\\
 \Delta\xi_u&=\sum_{h=0}^u\xi_{u-h}^{p^h}\otimes\xi_h,\qquad
 \Delta\tau_u=\tau_u\otimes1+\sum_{h=0}^u\xi_{u-h}^{p^h}\otimes\tau_h.
 \end{aligned}
\]
The retained quotients are
\[
 \Dcal_0=\Lambda(\tau_0),\qquad
 \Dcal_1=k[\xi_1]/(\xi_1^p)\otimes\Lambda(\tau_0,\tau_1).
\]
They are dual to \(\A(0)\) and \(\A(1)\) respectively, by the displayed coproducts, the generators and the dimensions \(2,4p\).

Write exponents of even generators in base \(p\).
Assign weight zero to the digits and odd generators retained in \(\Dcal_i\).
Each omitted digit \(\xi_u^{p^j}\) has weight \(2(p+1)^j\), and each omitted odd generator has weight one.
Add weights with multiplicities and filter decreasingly by weight at least a given integer.
A base-\(p\) carry strictly increases weight, even from a retained digit.
In the coproduct of an omitted even digit every proper cross term has on the left a digit in position \(j+h\), \(h>0\), of strictly larger weight.
For an omitted odd generator the cross terms with \(h=0\) have left weight at least two, and those with \(0<h<u\) have left weight at least \(2(p+1)\).
In \(\Dcal_1\) the term \(\xi_1\otimes\tau_0\) in \(\Delta\tau_1\) is retained.
The associated graded coalgebra is therefore \(\Dcal_i\) tensored with primitive factors, one polynomial factor truncated at height \(p\) for each omitted digit and one exterior factor for each omitted odd generator.

Give \(H_*Z'\) weight zero.
In the associated graded only the \(\Dcal_i\)-coaction remains.
By degreewise duality it is cofree on cogenerators in degrees at least \(a\).
For each internal degree \(t\) the normalized cobar complex has length at most \(t-a\), since every reduced factor has positive degree.
Only finitely many digits and weights occur there.
Thus vanishing of the cohomology of the associated graded in a bidegree implies vanishing in \eqref{eq:cotor} in that bidegree.

By the tensor product formula for the cobar cohomology, the retained factor contributes only at length zero.
The dual of an even truncated primitive factor of degree \(d'\) is again truncated polynomial, since \(j!\) is a unit for \(j<p\).
The resolution alternating multiplication by \(x\) and \(x^{p-1}\) contributes
\((pb+\epsilon)d'\) at length \(2b+\epsilon\), \(\epsilon=0,1\).
An odd factor of degree \(d'\) contributes \(bd'\) at length \(b\).

The least omitted odd degree is \(h_i\), and every omitted even degree satisfies \(d'\geq 2p^i q\), whence
\[
 pd'-2h_i\geq 2p^{i+1}(p-3)+2>0.
\]
An even factor can therefore fall short of \(h_i\) times the length by at most \(\max(0,h_i-d')\), once in total for that factor.
Among the omitted degrees \(2(p^u-1)p^j\) those below \(h_i\) are exactly
\[
 \begin{array}{ccc}
 i&\text{digits}&\text{sum of deficits}\\ \midrule
 0&\xi_1&1\\
 1&\xi_1^p,\ \xi_2&(2p-1)+1=2p .
 \end{array}
\]
This proves the asserted bounds.
\end{proof}

\begin{remark}
One may also recover the constants by the extension method of \cite{MW}.
Starting at \(\Dcal_1\), allow successively \(\tau_2,\xi_2,\xi_1^p\) in the quotient, truncating each new polynomial factor at height \(p\) relative to the preceding step.
Each new generator is primitive at the step where it is introduced. In particular \(\xi_1^p=0\) when \(\xi_2\) is introduced.
Dually these are normal extensions with one exterior or truncated polynomial quotient at a time.
Their length costs are those above, using \cite[Corollary~2.6]{MW}.
The last sub-Hopf algebra \(B\) agrees with \(\A\) below \(h_1\), and \(\A\) is free over \(B\), as required in \cite[Proposition~3.2]{MW}.
Indeed, homogeneous lifts \(x\) of a basis of \(k\otimes_B\A\) generate over \(B\) by degree induction.
In a relation \(\sum b_x x=0\), apply the coproduct and project the second factor to \(k\otimes_B\A\).
In the largest degree of the \(x\) occurring, this gives \(\sum b_x\otimes\bar x=0\) over those \(x\), forcing their coefficients to vanish.
For \(\Dcal_0\) the corresponding list is \(\tau_1,\xi_1\).
We use only the vanishing direction, without claiming optimal intercepts.
\end{remark}

\section{From the two estimates to a single map}\label{sec:return}

\begin{lemma}\label{lem:descent}
Let \(Z'\) be bounded below and let \(\pi_j Z'\) be finite \(p\)-groups for \(j\leq0\).
If \(l\geq0\) and \(E_2^{s,s}(Z')=0\) for all \(s\geq l+1\), then
\[
 \pi_0 Z'_{l+1}\longrightarrow\pi_0 Z'_l
\]
is the zero homomorphism.
\end{lemma}
\begin{proof}
For \(s\geq l+1\) and \(x\in\pi_0 Z'_s\), \(j_s x\) is a \(d_1\)-cycle.
Thus \(j_s x=j_s k_{s-1}y\) for some \(y\in E_1^{s-1,s}\).
By \eqref{eq:adams} the class \(x-k_{s-1}y\) lifts one stage higher and has the same image at level \(l\).
Iterating shows that every element of the asserted image comes from every higher stage.
Compare \cite[(3.2) and proof of Lemma~3.3(b)]{HPS}. In that setting completeness is used to finish the argument.

We now eliminate infinite filtration in the local groups.
Since \(\I\) is connective, the maps \(Z'\to P_0=\tau_{\leq0}Z'\) induce isomorphisms on \(\pi_0\) at every stage.
The truncated spectrum \(P_0\) is built by extensions from
\(b=\sum_{j\leq0}\operatorname{length}_R\pi_j Z'<\infty\)
shifts of \(H\), using the Postnikov tower and composition series.
Write \(t_i(W'):\I^{\wedge i}\wedge W'\to W'\) for the composite transition.
Multiplication splits the unit on \(H\), so \(t_1(H)=0\).
In a triangle \(U'\xrightarrow{f} W'\to V'\) with \(t_a(U')=0=t_c(V')\), exactness gives \(t_c(W')=fg\) for some \(g\).
By naturality
\[
 t_{a+c}(W')=f\,t_a(U')\,(1_{\I^{\wedge a}}\wedge g)=0 .
\]
Thus \(t_b(P_0)=0\).
Smash with \(\I^{\wedge l}\), permuting identical factors if needed.
The image from stage \(l+b\) to stage \(l\) on \(\pi_0\) is zero.
If \(b=0\), the target is already zero. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ann}]
Apply Proposition~\ref{prop:ends} and Lemma~\ref{lem:intercept} to the middle row of \eqref{eq:grid}.
For \(t=s\) the excess of the required lower bound on \(t\) over \(s\) is
\[
 \mu_A(s)=D(2s-N)+p^2-3p-2,\qquad
 \mu_C(s)=q(2s-N)-2 .
\]
Both functions are strictly increasing.
Put \(r=r_N\) as in Theorem~\ref{thm:ann}.
For \(p\geq5\) set \(\epsilon_N=2\ceil{N/2}-N\in\{0,1\}\).
Then
\begin{equation}\label{eq:margins}
 \begin{aligned}
 \mu_A(r-1)&=D\epsilon_N+p^2-3p-2\geq8,\\
 \mu_C(r)&=q(2+\epsilon_N)-2\geq6 .
 \end{aligned}
\end{equation}
At \(p=3\), with \(r=2+\floor{N/2}\), the pair \((\mu_A(r-1),\mu_C(r))\) is \((14,6)\) for even \(N\), and \((6,4)\) for odd \(N\).
In particular \(r\geq2\) in every case.
Using \(1+\ceil{N/2}\) at three would instead give \((-2,2)\) for even \(N\).

Smash \eqref{eq:grid} with \(\I^{\wedge s}\) at each stage.
We now use numerical subscripts for the tower indices.
Lemma~\ref{lem:descent} gives zero homomorphisms
\[
 \pi_0 C_r\to\pi_0 C_{r-1},\qquad
 \pi_0 A_{r-1}\to\pi_0 A_{r-2}.
\]
Take \(x\in\pi_0 B_r\).
Its image in \(\pi_0 B_{r-1}\) maps to zero in \(\pi_0 C_{r-1}\) and therefore comes from \(\pi_0 A_{r-1}\).
All choices differ by the horizontal connecting image at that stage, with the relative version given by \eqref{eq:images}.
The next transition kills the entire group \(\pi_0 A_{r-1}\).
Thus \(\pi_0 B_r\to\pi_0 B_{r-2}\) is zero.
This use of consecutive steps is the triangle argument of \cite[proof of Lemma~2.1]{HPS}.
Using just the larger exponent of two end groups would not control an extension, as the extension of \(k\) by \(k\) with middle group \(\Z/p^2\Z\) illustrates.

Finally the scalar \(p:S^0_{(p)}\to S^0_{(p)}\) lifts through \(\I\), since its composite with the unit of \(H\) is zero.
Smashing \(r\) copies and then smashing with \(B\) shows that \(p^r\) on \(\pi_0 B\) factors through the zero homomorphism just proved.
By construction \(\pi_0 B=[S(NV)_+,Y]^G_{(p)}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(n\geq1\) take the maps \(\eta,\varepsilon\) and the integer \(d\) of Proposition~\ref{prop:pair}.
Set \(N=n+d\) and \(r=r_N\).
In the genuine cofibre sequence
\[
 S(NV)_+\longrightarrow S^0\xrightarrow{a_{NV}} S^{NV}
\]
the restriction of \(p^r\eta\) to the first term is zero by Theorem~\ref{thm:ann}.
Exactness supplies a genuine map \(u_N:S^{NV}\to Y\) satisfying
\begin{equation}\label{eq:real}
 u_Na_{NV}=p^r\eta\quad\text{in }[S^0,Y]^G_{(p)} .
\end{equation}
All differences of lifts come from \([\Sigma S(NV)_+,Y]^G_{(p)}\), which maps to zero after taking geometric \(G\)-fixed points since \(S(NV)^G=\varnothing\).
Now form
\[
 f_n=\Sigma^{-dV}(\varepsilon u_N)\in M_n.
\]
Taking \(\Phi^G\) in \eqref{eq:real} sends \(a_{NV}\) to the identity and deletes the shift \(dV\).
Thus \(d_n(f_n)=p^r\) and \(f_n a_{nV}=p^{r-1}\Theta=\Theta^r\).
In the two cases the exponents are
\[
 1+\ceil{(n+2p-1)/2}=p+1+\floor{n/2},\qquad
 2+\floor{(n+4)/2}=4+\floor{n/2}.
\]
This proves the upper bound at every stage.
Lemma~\ref{lem:integral} transfers the exponent to the integral image. The lower bound is \eqref{eq:lower}. Division by \(n\) proves the limit.
\end{proof}

\begin{corollary}\label{cor:algebra}
The graded degree image \(\bigoplus_{n\geq0} I_n t^n\subset R[t]\), with \(I_0=R\), is not a finitely generated \(R\)-algebra.
\end{corollary}
\begin{proof}
Smash products give \(I_nI_j\subseteq I_{n+j}\).
In a finite homogeneous generating set every nonzero generator of positive degree \(n\) has coefficient valuation divided by \(n\) strictly greater than \(1/2\), by \eqref{eq:lower}.
The minimum of these finitely many ratios is a lower bound on the ratio for every positive-degree homogeneous element, by multiplication and the valuation inequality for sums.
This contradicts Theorem~\ref{thm:main}. Any finite generating set can be replaced by its homogeneous components.
\end{proof}

\section{Limits and completion}\label{sec:limits}

Here we distinguish the original tower from the levelwise completed tower.
The qualitative limit calculation has a direct antecedent in Carlsson's proof of the Segal conjecture. It does not provide the quantitative estimate of Theorem~\ref{thm:main}.
Write \(\Z_p\) for the \(p\)-adic integers.

\begin{proposition}\label{prop:limits}
For the tower \eqref{eq:tower}, the groups \(K_n=\ker(d_n:M_n\to I_n)\), \(n>0\), are finite \(p\)-groups and form a pro-zero system. We have
\[
 \varprojlim M_n=\varprojlim I_n=0,\qquad
 \lone M_n\xrightarrow{\ \cong\ }\lone I_n\cong\Z_p/R\ne0 .
\]
Both limits, ordinary and first derived, of \(M_n\otimes_R\Z_p\) vanish.
\end{proposition}
\begin{proof}
The groups \(M_n^\Z\) are finitely generated, and their rational ranks for \(n>0\) are one by rational equivariant splitting
\cite[Lemma~1.2 and Theorem~2.3]{GQ}.
Indeed the only subgroup with fixed dimension zero is \(G\), with trivial Weyl group.
Equivalently, the kernel of the Euler image is a quotient of \([\Sigma S(nV)_+,S^0]^G\), finite by cellular induction using positive integer stems of the equivariant sphere.
By Lemma~\ref{lem:integral}, \(d_n\) has rank one.
Hence \(K_n\) is finite \(p\)-primary, and \(\lone K_n=0\) by the Mittag--Leffler condition.

Carlsson uses a complete universe and defines completed cohomotopy by taking the inverse limit over a finite exhaustion, with the mapping group of each finite complex first tensored with \(\Z_p\) \cite[pp.~192--194, 197]{Car}.
The exhaustion by \(S^{nV}\) has finite type. In each block the successive cofiber is \(S^{(n-1)\rho_L}\wedge\Sigma S(\rho_L)_+\).
Over the free \(G/L\)-cells of \(S(\rho_L)\) the representation factor untwists, so new cells start in dimension \((n-1)q+1\).
Smashing the finitely many block filtrations and taking the diagonal gives only finitely many cells in each dimension.
His Theorems~A(a) and~C on p.~198 apply to every nonzero real representation of a finite \(p\)-group.
For \(S^{\infty V}=\operatorname{colim}_n S^{nV}\) this gives
\[
 \varprojlim_n (M_n^\Z\otimes\Z_p)=0 .
\]
The bonding maps are the restrictions along the indicated representation inclusions, precisely \eqref{eq:tower}.
For the cofinal even sequence compare \cite[(2.1)]{BR}, where the reduced complex regular representation has underlying real representation \(2V\).
The natural map \(M_n\to M_n\otimes_R\Z_p\) is injective by finite generation over \(R\).
Thus \(\varprojlim M_n=0\), whence \(\varprojlim K_n=0\).
For a tower of finite groups the stabilized image at each stage is the projection of the inverse limit, so the kernel tower is pro-zero.

By \eqref{eq:lower}, the ideals decrease to zero and are cofinal with the powers of \(p\).
Apply the inverse limit exact sequence to
\(0\to I_n\to R\to R/I_n\to0\) with constant middle tower.
It gives \(\lone I_n=\Z_p/R\), nonzero since \(R\) is countable and \(\Z_p\) is uncountable.
The sequence \(0\to K_n\to M_n\to I_n\to0\) now gives the asserted isomorphism, since countable towers have no higher derived limits.
Dropping the term at zero does not change the limits.
Finally the levelwise completions are compact groups with continuous transitions.
The equations defining surjectivity of \(1-\text{shift}\) on their product can be solved for every finite set of indices by backward substitution, hence simultaneously by compactness.
This proves vanishing of the completed first derived limit.
\end{proof}

\begin{remark}\label{rem:seg}
One can also check the vanishing of the original inverse limit using augmentation completion at the finite stages.
Let \(J_G\) be the augmentation ideal of the integral Burnside ring.
In \(A(G)/p\), its image is spanned by \(x_L=[G/L]\) and \(y=[G/1]\).
One has \(x_L^2=x_Ly=y^2=0\) and \(x_Lx_{L'}=y\) for \(L\ne L'\).
Thus \(J_G^3\subseteq pA(G)\), a rank-two calculation valid also at two.
For \(M=M_n^\Z\), \(\bigcap_j J_G^j M\subseteq\bigcap_j p^jM\), whose intersection with the \(p\)-primary torsion is zero by finite generation.
In particular \(K_n\), canonically identified with this torsion for \(n>0\), injects into the \(J_G\)-adic completion of \(M_n^\Z\).

The Segal theorem for finite complexes \cite[Theorem~0.1]{Lu}, applied in reduced form by splitting off the basepoint, identifies the latter completion naturally with
\[
 [\Sigma^\infty(EG_+\wedge_G S^{nV}),S^0].
\]
The homotopy colimit of the sources is contractible.
Indeed \(EG_+\wedge S^{\infty V}\) is contractible on underlying spaces up to homotopy and has trivial fixed spaces at nonidentity subgroups.
The cellular models allow passage to orbits.
The Milnor exact sequence for maps out of a sequential homotopy colimit surjects in degree zero onto the limit of these groups.
It follows that \(\varprojlim K_n=0\), and then \(\varprojlim M_n=0\) by \(\varprojlim I_n=0\).
This argument uses integral completion only at finite stages.
\end{remark}

\appendix
\section{The twisted Dickson quotient}\label{app:block}

Here we verify the block used in Proposition~\ref{prop:under}.
We test the highest operation directly with the action used in the text.
Use \(S_\Delta,C_0,D_0,J_0,\ell_0,R_0\) from Section~\ref{sec:under}.

\begin{lemma}\label{lem:block}
The image \(e^*R_0\) is freely generated over \(\A(1)\) by
\(z=ab\,\ell_0^{m-1}J_0\) in degree \(p^2-3\).
\end{lemma}
\begin{proof}
First compute its dimension without assuming that the coinvariant algebra is a regular representation.
The polynomial ring \(k[u,v]\) is finite free over \(k[C,D']\), where \(C,D'\) act by \(C_0,D_0\).
Indeed, adjoin \(u,v\) in that order with monic relations
\[
 u^{p^2-1}-D'u^q+C=0,\qquad D_0(u,v)-D'=0.
\]
Eliminating \(D'\) and \(C\) recovers \(k[u,v]\).
The rank is \((p^2-1)pq=|K|\).
The polynomials \(C_0,D_0\) are invariant by \eqref{eq:chern}.
After tensoring with \(\Lambda(a,b)\), the image of the idempotent is finite projective over this connected base, hence of constant rank.

In the fibre \(C=-1,D'=0\) over \(\F_{p^2}\), every ordered \(k\)-basis \(u,v\) of \(\F_{p^2}\) gives a point, since the product in \eqref{eq:chern} is \(T^{p^2-1}-1\).
There are \(|K|\) distinct such points, accounting for the entire length.
They form one free transitive orbit.
Tensoring its functions with the exterior algebra under the diagonal action gives four regular modules, by transporting a basis from one point around the orbit.
Thus \eqref{eq:rank} gives dimension \(4p\) for the projection, also in the fibre \(C=D'=0\).

Under pullback \(ab\,\ell_0^{m-1}\) transforms by \(\det^m\).
The character in \(b_\chi^*\) cancels it.
Summing \(J_0\) over the upper triangular group gives \(-q^2 U_2\), by \(\sum_{t\in k}(u+tv)^q=-v^q\).
The remaining operation \(1-s^*\) on this polynomial gives \(q^2J_0\).
Since \(c=q^2\) in \(k\), we have \(e^*z=z\).

Put \(P_1=\mathcal P^1\). We have \(P_1\ell_0=0\) and \(P_1 U_i=-U_i^2\).
The derivation rules and \(q!=-1\) in \(k\) give
\begin{equation}\label{eq:highest}
 \beta P_1\beta z=\ell_0^m J_0,\qquad
 P_1^{\circ q}\beta P_1\beta z=-(uv)^m J_0^{p+m}.
\end{equation}
For the first formula use \(\beta(ab)=ub-av\). For the second, \(P_1^{\circ q}J_0=-J_0^p\).
To see that the last expression is nonzero, work in the component where the exponents of \(u,v\) are both \(m\) modulo \(q\).
After removing \((uv)^m\), the ideal of relations is \((D_0,U_1^{p+1})\) in \(k[U_1,U_2]\).
The functional
\[
 F'\longmapsto [U_1^pU_2^{m+1}]\,(U_2-U_1)F'
\]
kills that entire ideal, since \((U_2-U_1)D_0=U_2^{p+1}-U_1^{p+1}\).
It takes the value \((-1)^{m+1}\) on \(-J_0^{p+m}\).

For clarity, let \(Q_1=P_1\beta-\beta P_1\).
The Adem relations give \(P_1^{\circ p}=0\),
\(P_1\beta P_1=\beta\mathcal P^2+\mathcal P^2\beta\) and \(P_1^{\circ2}=2\mathcal P^2\).
Consequently \([P_1,Q_1]=0\) and \(\beta Q_1+Q_1\beta=0\). Commuting the latter equation with \(P_1\) gives \(2Q_1^2=0\).
The \(4p\) words
\[
 \beta^i Q_1^j P_1^{\circ t},\qquad i,j\in\{0,1\},\quad 0\leq t<p,
\]
therefore span \(\A(1)\).
Left multiplication by \(P_1^{\circ(q-t)}\beta^{1-i}Q_1^{1-j}\) completes each word to \(P_1^{\circ q}\beta Q_1\) up to sign, since \([P_1,\beta Q_1]=0\). This is the top word in \eqref{eq:highest}.
No word kills \(z\).
The only equal-degree pairs are \(Q_1P_1^{\circ t}\) and \(\beta P_1^{\circ(t+1)}\), separated by left multiplication by \(\beta\).
Thus the word images are independent and fill the \(4p\)-dimensional block.
\end{proof}

\section{Arithmetic checks}\label{app:checks}

We record two checks of the parameter choices. They concern the bounds, not the unknown exact values of \(e_n\).
Put \(x_0=p-5\) for \(p\geq5\).
The three proper-subgroup bounds in \eqref{eq:conn} become
\[
 x_0^2+11x_0+28,\qquad x_0^2+9x_0+19,\qquad 1.
\]
Write \(n=2a+\delta\), \(\delta=0,1\). At \(N=n+2p-1\) one has \(\epsilon_N=1-\delta\).
The two margins of \eqref{eq:margins} are
\[
 (1-\delta)D+x_0^2+7x_0+8,\qquad (3-\delta)(x_0+4)-2 .
\]
At three \(N=n+4\) preserves the parity instead.
In the table \(b_1\) is the underlying greatest degree before desuspension and the pairs are \((\mu_A(r-1),\mu_C(r))\).
\[
 \begin{array}{rrrrrrr}
 p&\epsilon_s&d_F&b_1&d&n\ \text{even}&n\ \text{odd}\\ \midrule
 3 &-1&24&33&4&(14,6)&(6,4)\\
 5 &1&160&193&9&(32,10)&(8,6)\\
 7 &-1&896&577&13&(74,16)&(26,10)\\
 11&-1&22528&2401&21&(206,28)&(86,18)
 \end{array}
\]
For a separate check on the intercepts, initialize \(f(0)=0\) and \(f(s)=+\infty\) for \(s>0\).
For each omitted factor in Lemma~\ref{lem:intercept}, replace \(f(s)\) simultaneously by
\(\min_{0\leq j\leq s}(f(s-j)+g(j))\), where \(g(j)\) is its resolution degree.
In any finite range one need only include the least odd factor and the listed low even factors, since the least odd factor absorbs arbitrary length.
For \(i=0\) the deficit \(h_i s-f(s)\) is one for \(s\geq1\).
For \(i=1\) it is \(2p-1\) at length one and \(2p\) thereafter.
This checks the associated graded estimate only.


\begin{thebibliography}{99}

\bibitem{Ar}
G.~Arone,
\emph{Iterates of the suspension map and Mitchell's finite spectra with \(A_k\)-free cohomology},
Math. Res. Lett. \textbf{5} (1998), 485--496.
\doi{10.4310/MRL.1998.v5.n4.a6}.

\bibitem{BHZ}
W.~Balderrama, Y.~Hou and S.~Zhang,
\emph{\(C_{p^n}\)-equivariant Mahowald invariants},
Proc. Lond. Math. Soc. (3) \textbf{133} (2026), e70201.
\doi{10.1112/plms.70201}.

\bibitem{BHZself}
W.~Balderrama, Y.~Hou and S.~Zhang,
\emph{Equivariant \(v_{1,\vec{0}}\)-self maps},
Bull. Lond. Math. Soc. \textbf{58} (2026), e70288.
\doi{10.1112/blms.70288}.

\bibitem{BH}
T.~Barthel, M.~Hausmann, N.~Naumann, T.~Nikolaus, J.~Noel and N.~Stapleton,
\emph{The Balmer spectrum of the equivariant homotopy category of a finite abelian group},
Invent. Math. \textbf{216} (2019), 215--240.
\doi{10.1007/s00222-018-0846-5}.

\bibitem{BR}
H.~S.~Bergsaker and J.~Rognes,
\emph{The Segal conjecture for smash powers},
J. Topol. \textbf{16} (2023), 567--587.
\doi{10.1112/topo.12290}.

\bibitem{Car}
G.~Carlsson,
\emph{Equivariant stable homotopy and Segal's Burnside ring conjecture},
Ann. of Math. (2) \textbf{120} (1984), 189--224.
\doi{10.2307/2006940}.

\bibitem{GQ}
J.~P.~C.~Greenlees and J.~D.~Quigley,
\emph{Ranks of \(RO(G)\)-graded stable homotopy groups of spheres for finite groups \(G\)},
Proc. Amer. Math. Soc. Ser. B \textbf{10} (2023), 101--113.
\doi{10.1090/bproc/140}.

\bibitem{HHR}
M.~A.~Hill, M.~J.~Hopkins and D.~C.~Ravenel,
\emph{On the nonexistence of elements of Kervaire invariant one},
Ann. of Math. (2) \textbf{184} (2016), 1--262.
\doi{10.4007/annals.2016.184.1.1}.

\bibitem{HPS}
M.~J.~Hopkins, J.~H.~Palmieri and J.~H.~Smith,
\emph{Vanishing lines in generalized Adams spectral sequences are generic},
Geom. Topol. \textbf{3} (1999), 155--165.
\doi{10.2140/gt.1999.3.155}.

\bibitem{Ir}
K.~Iriye,
\emph{On images of the fixed-point homomorphism in the \(\Z/p\)-equivariant stable homotopy groups},
J. Math. Kyoto Univ. \textbf{29} (1989), 159--163.
\doi{10.1215/kjm/1250520312}.

\bibitem{Lu}
W.~L\"uck,
\emph{The Segal conjecture for infinite discrete groups},
Algebr. Geom. Topol. \textbf{20} (2020), 965--986.
\doi{10.2140/agt.2020.20.965}.

\bibitem{Mat}
A.~Mathew,
\emph{Torsion exponents in stable homotopy and the Hurewicz homomorphism},
Algebr. Geom. Topol. \textbf{16} (2016), 1025--1041.
\doi{10.2140/agt.2016.16.1025}.

\bibitem{MM}
J.~P.~May and R.~J.~Milgram,
\emph{The Bockstein and the Adams spectral sequences},
Proc. Amer. Math. Soc. \textbf{83} (1981), 128--130.
\doi{10.1090/S0002-9939-1981-0619997-8}.

\bibitem{MW}
H.~Miller and C.~Wilkerson,
\emph{Vanishing lines for modules over the Steenrod algebra},
J. Pure Appl. Algebra \textbf{22} (1981), 293--307.
\doi{10.1016/0022-4049(81)90104-3}.

\bibitem{Mil}
J.~Milnor,
\emph{The Steenrod algebra and its dual},
Ann. of Math. (2) \textbf{67} (1958), 150--171.
\doi{10.2307/1969932}.

\bibitem{Mit}
S.~A.~Mitchell,
\emph{Finite complexes with \(A(n)\)-free cohomology},
Topology \textbf{24} (1985), 227--246.
\doi{10.1016/0040-9383(85)90057-6}.

\bibitem{RV}
H.~Reich and M.~Varisco,
\emph{On the Adams isomorphism for equivariant orthogonal spectra},
Algebr. Geom. Topol. \textbf{16} (2016), 1493--1566.
\doi{10.2140/agt.2016.16.1493}.

\bibitem{San}
K.~Sankar,
\emph{Equivariant Steinberg summands},
Homology Homotopy Appl. \textbf{22} (2020), no.~2, 203--220.
\doi{10.4310/HHA.2020.v22.n2.a13}.

\end{thebibliography}
\end{document}